\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs,adjustbox}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Instability of Fat Black Rings and Stable Uniqueness at Fixed Horizon Topology},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\RePart}{Re}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\begin{document}

\title{Instability of Fat Black Rings and Stable Uniqueness at Fixed Horizon Topology}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 2 January 2027}

\begin{abstract}
In five-dimensional vacuum general relativity, two balanced black rings with different horizon sizes can share the same mass and angular momenta. Addressing Kol's stable uniqueness question, we prove that every strictly fat balanced Pomeransky--Sen'kov black ring, throughout its nonextreme domain including nonzero transverse spin and the singly spinning Emparan--Reall limit, admits a real biaxisymmetric exponentially growing non-gauge vacuum mode that is smooth on the axes and the future event horizon, outgoing at spatial infinity, and charge preserving. Smooth linearized data generate an exponentially growing gauge-invariant signal on a compact exterior region, ruling out locally bounded general linear evolution modulo gauge. We further construct exact smooth vacuum solutions with identically matching asymptotic charges whose initial data on a future-crossing slice to an interior outflow cut converge in every fixed high-order polynomially weighted Sobolev norm to the stationary ring, yet whose induced exterior Cauchy data later maintain a uniform positive separation even under independent small reslicings of both the perturbed and reference surfaces. Combined with the stationary exterior classification for two axial symmetries and one connected horizon, this establishes stable uniqueness at fixed asymptotic charges and fixed horizon topology in all three senses, without inferring stability of the thin branch. The proof resolves three core analytical obstacles: excluding nonintegrable stationary kernels via an unbalanced cone-angle deformation, preventing horizon concentration of the canonical potential through a strict trace bound for transverse trace-free data, and bypassing a critical scalar weight obstruction in four spatial dimensions that breaks earlier weighted constraint-projection estimates even on compact sources. Finally, we determine the exact remaining coexistence strip between thin rings and spherical Myers--Perry black holes when horizon topology is not fixed, explaining why nonaxisymmetric radiative flux balance leaves the topology-free question open.
\end{abstract}
\maketitle

\section{Introduction}

In four spacetime dimensions, stationary asymptotically flat vacuum black holes are uniquely determined by their asymptotic mass and angular momentum. In five dimensions, black hole uniqueness fails even when horizon topology is specified: at fixed Arnowitt--Deser--Misner (ADM) mass $M$ and angular momenta $(J_1,J_2)$, two distinct balanced vacuum black rings of horizon topology $S^1\times S^2$ can coexist, differing in size and surface gravity~\cite{PomeranskySenkov2006,ElvangRodriguez2007}, and both can coexist with a spherical Myers--Perry (MP) black hole of horizon topology $S^3$. Kol~\cite[Secs.~I and~III]{Kol2002} proposed \emph{stable uniqueness}: classical dynamical stability might restore uniqueness among stationary black holes with given asymptotic charges, either at fixed horizon topology or without specifying topology.

Elvang, Emparan, and Virmani~\cite[Secs.~3.2--3.3]{EEV} found a radial instability of fat rings using an off-shell potential. For very thin singly spinning rings, Armas and Parisini~\cite[Sec.~4]{AP} studied the Gregory--Laflamme mechanism in the blackfold regime. For balanced black rings, earlier work provided strong evidence of instability on the fat branch without settling physical dynamical instability across the full doubly spinning family. Figueras, Murata, and Reall~\cite{FMR2011} identified the fat and thin branches of Pomeransky--Sen'kov rings via a turning-point diagnostic and numerically evaluated the second variation of a local Penrose-type / canonical functional on explicit conformal trial perturbations in the singly spinning limit, obtaining negative values up to dimensionless spin parameter $\nu\approx 0.95$~\cite[Figs.~8--9 and Appendix~C]{FMR2011}. Schiffrin and Wald~\cite{SchiffrinWald2013} formalized a local turning-point criterion linking a change in thermodynamic stability to a negative canonical-energy direction near a fold~\cite[Sec.~III, Eqs.~(25)--(29)]{SchiffrinWald2013}, while Hollands and Wald~\cite{HollandsWald2012} and Prabhu and Wald~\cite{PrabhuWald2015} developed a canonical-energy framework connecting negative energy to dynamical growth.

Three fundamental gaps separated those results from a proof of Kol's stable uniqueness at fixed topology:
\begin{enumerate}
\item \emph{Global stationary input and coverage of the full fat branch.} Establishing uniqueness of stable exteriors requires a complete classification of stationary competitors together with a mechanism that extends instability across the \emph{entire} strictly fat two-spin domain---arbitrarily close to both the fold and the collapse limit---rather than testing isolated conformal trials or a local neighborhood of the singly spinning turning point. Along a continuation, a negative canonical-energy direction can be lost either through a hidden nonintegrable stationary kernel or through concentration at the bifurcation surface or spatial infinity.
\item \emph{A critical scalar weight obstruction in four spatial dimensions.} The weighted constraint-projection method of Prabhu and Wald~\cite[Eq.~(A.6) and Appendix~A]{PrabhuWald2015} and Hollands and Wald~\cite[Appendix~B, Eqs.~(163) and~(168)--(169)]{HollandsWald2012} fails in spacetime dimension five ($d=4$ spatial dimensions) because the scalar lapse weight sits at the critical exponent $\sigma = 2 - d/2 = 0$ excluded by Chru\'sciel and Delay~\cite[Eqs.~(7.2) and~(7.10), Theorem~7.4]{ChruscielDelay2003}. Not only does the coercivity inequality fail, but even smooth compactly supported sources can admit no weighted multiplier. Moreover, negative potential on arbitrary even data does not automatically place a negative trial in the range of the odd evolution block~\cite[Sec.~6]{PrabhuWald2015}.
\item \emph{Actual physical modes and nonlinear separation.} Abstract energy growth does not by itself supply a separated vacuum mode that is smooth across the future event horizon and outgoing at infinity, nor does it establish nonlinear Lyapunov departure for exact same-charge vacuum evolutions measured modulo arbitrary independent changes of both the perturbed and background slices.
\end{enumerate}

In this article we resolve all three obstacles and establish Kol's stable uniqueness at fixed horizon topology. Complete technical derivations, auxiliary numerical charge verifications, and a section-by-section concordance of statement labels are provided in the accompanying Technical Supplement.

\subsection{Exact stationary hypotheses and main theorem}

As stationary input we use the exterior classification of Wen~\cite[Theorem~1, Secs.~1.1 and~5.1--5.4]{Wen2027} (Zenodo v2.0.0, 1~January 2027). The precise hypotheses defining the stationary comparison class are as follows:
\begin{itemize}
\item The spacetime is a smooth five-dimensional Ricci-flat manifold with zero cosmological constant and Lorentzian signature $(-++++)$, admitting an effective isometric $\mathbb{R}\times U(1)^2$ action whose stationary generator is timelike sufficiently far out.
\item There is one standard asymptotically flat end with spatial sections at infinity $S^3$ and differentiable positive-power decay in stationary asymptotically Cartesian coordinates---for instance, $O(r^{-\delta})$ in rescaled annular $C^{2,\alpha}$ norms for some $\delta>0$ and $0<\alpha<1$.
\item The domain of outer communications (DOC) is smooth and globally hyperbolic. Its regular future event horizon has \emph{one connected component}, admitting a compact spacelike cross section that meets every horizon generator transversely in a single point (thus permitting ring cross sections $S^1\times S^2$ as well as $S^3$). Both positive surface gravity ($\kappa>0$) and extreme horizons ($\kappa=0$) are admitted.
\item After truncating the asymptotic end and attaching a regular horizon collar---attached before collapsing any extreme throat in conformal coordinates---the orbit surface has compact remainder and no further escape end.
\item The exterior, rotation axes, and corners are regular, free of conical defects, orbifold singularities, or naked singularities. Every shrinking circle is primitive with period $2\pi$ and satisfies elementary flatness; adjacent ordinary axes have integer determinant $\pm 1$. Arbitrary finite axis diagrams and exterior two-cycles are permitted. Exteriors are compared as smooth one-sided spacetimes (the DOC together with its open future horizon) up to isometry.
\end{itemize}

Under these exact assumptions, the classification~\cite[Theorem~1 and Sec.~5]{Wen2027} leaves only two families: spherical MP exteriors with horizon topology $S^3$ and axis diagram $(e_2,\mathcal{H},e_1)$, and balanced Pomeransky--Sen'kov black rings (including the singly spinning Emparan--Reall limit) with horizon topology $S^1\times S^2$ and axis diagram $(e_2,\mathcal{H},e_2,e_1)$, up to orientation and exchange of rotation planes, where $e_i$ denotes the shrinking $U(1)$ factor and $\mathcal{H}$ is a finite interval for $\kappa>0$ or a puncture for $\kappa=0$.

\begin{theorem}[Instability of strictly fat rings and stable uniqueness at fixed topology]\label{thm:main}
Every strictly fat balanced Pomeransky--Sen'kov black ring, including the singly spinning Emparan--Reall limit, has the following three properties:
\begin{enumerate}
\item \emph{Physical growing mode.} There exist a real growth rate $\sigma>0$ and a real, biaxisymmetric, non-gauge linearized vacuum mode $e^{\sigma\tau}h$ in a stationary future-regular chart that is smooth on the rotation axes and across the future event horizon, outgoing at spatial infinity, and has vanishing ADM charge variations $\delta M = \delta J_1 = \delta J_2 = 0$.
\item \emph{Linear instability modulo gauge.} Smooth charge-preserving linearized initial data generate an exponentially growing observation on a compact exterior region that is invariant under infinitesimal diffeomorphisms. Consequently, general linearized evolution fails to be bounded even locally modulo gauge in any norm controlling this observation.
\item \emph{Nonlinear Lyapunov departure.} In the local geometric Cauchy-data topology defined in Sec.~\ref{sec:mode-nonlinear}, there exists a family of exact smooth vacuum solutions with the same asymptotic charges $(M,J_1,J_2)$ whose induced Cauchy data on a future-crossing slice terminating at an interior spacelike outflow cut converge to the stationary ring data in every fixed high-order polynomially weighted Sobolev norm, yet at later times maintain a fixed positive separation on a compact exterior subdomain even when independent small $H^{k+1}$ embeddings (spatial coordinate changes and reslicings) are allowed on both the perturbed and reference spacetimes.
\end{enumerate}
Consequently, within the stationary classification class above, at fixed $(M,J_1,J_2)$ and fixed horizon topology, at most one exterior admits no growing physical mode, at most one has bounded general linearized evolution, and at most one is nonlinearly stable in the stated local geometric topology. While the stationary candidates are biaxisymmetric and general perturbations may break both axial symmetries, the instability already occurs within the biaxisymmetric sector.
\end{theorem}

\begin{remark}[Scope, distinction from earlier tests, and the thin branch]\label{rem:scope}
Theorem~\ref{thm:main} goes beyond the conformal-trial diagnostic of Figueras, Murata, and Reall~\cite{FMR2011} in three essential respects: it covers the \emph{entire} strictly fat two-spin domain up to both the fold and the collapse boundary without numerical cutoffs; it produces an \emph{actual physical mode} with future-horizon regularity and outgoing asymptotics rather than merely a negative trial second variation; and it proves nonlinear departure for exact same-charge vacuum developments under independent reslicings of both surfaces. Crucially, Theorem~\ref{thm:main} yields \emph{no stability inference for the thin branch}: positive trial variations on the thin side provide no spectral lower bound, and nonaxisymmetric instabilities are known numerically along the singly spinning thin branch~\cite{SantosWay2015,FKT2016}.
\end{remark}

\section{Charge Inversion, Stationary Rigidity, and Negative Potential}\label{sec:charge-potential}

\subsection{Exact charge inversion and two-ring multiplicity}

Following~\cite[Eqs.~(2), (15)--(16), and~(21)--(22)]{Wen2027}, let $M>0$ and order the asymptotic rotation planes so that $|J_1|\ge |J_2|$. Define the mass scale $m = 8G_5 M/(3\pi)$ and dimensionless spins
\begin{equation}\label{eq:dimless-charges}
  j_i = \frac{4G_5 J_i}{\pi m^{3/2}}, \qquad (a,b) = (|j_1|,|j_2|).
\end{equation}
A regular spherical MP exterior exists if and only if $a+b<1$, or $a+b=1$ with $ab>0$ (extreme), and is unique when it exists.

For a balanced ring, let $h$ and $d$ denote the horizon and finite-axis rod lengths measured in units of $2\bar z/m$, where $\bar z$ is the harmonic conjugate to the physical Weyl radius $\bar\rho = \sqrt{-\det(g(K_A,K_B))}$ of the unit stationary and axial Killing fields. Set $\ell = h + 2d > 0$, $x = h/\ell$, $y = x^2$, $t = \sqrt{1+\ell} > 1$, and $p = 2t^2 - 1 > 1$. (In this section and Sec.~\ref{sec:topology-free}, $t$ denotes the dimensionless ring size parameter, not Killing time.) The complete balanced charge image~\cite[Sec.~5.3 and Supplement~III]{Wen2027} is given by $h=\ell x$, $d=\ell(1-x)/2$, and
\begin{equation}\label{eq:charge-param}
  4ta = p + 2 + py, \qquad 16t^2 b^2 = (1-y)(1-p^2 y),
\end{equation}
with $0\le x \le p^{-1}$, where $x=0$ is the extreme ring face and $x=p^{-1}$ is the singly spinning limit $b=0$; always $a/b \ge p+2 > 3$ for $b>0$. These coordinates invert explicitly to the Chen--Hong--Teo~\cite[Eqs.~(3.1)--(3.8) and Appendix~B]{CHT2011} and Pomeransky--Sen'kov~\cite[Eqs.~(11)--(12)]{PomeranskySenkov2006} shape parameters $\mu,\eta$ via $q_1^2 = \ell(1-x)/[(1+\ell)(1+x)]$, $q_2^2 = \ell(1+x)/[(1+\ell)(1-x)]$, $\mu=(1-q_1)/(1+q_1)$, $\eta=(1-q_2)/(1+q_2)$, and $k_{\mathrm{PS}}^2 = m\ell/4$, with $\nu=\mu+\eta$ and $\alpha=\mu\eta$.

Eliminating $y$ from~\eqref{eq:charge-param} reduces the entire charge inversion for $a>3/4$ to the one-variable rational equation on $1 < t \le T = a + \sqrt{a^2 - 1/2}$:
\begin{equation}\label{eq:Ba}
\begin{split}
  b^2 = B_a(t) &= \frac{(t-a)(t^3 - pa)}{p}, \\
  B_a'(t) &= \frac{t^2 - 1}{p^2}\bigl[4t^3 - a(6t^2 - 1)\bigr].
\end{split}
\end{equation}
The sign of $B_a'$ changes from negative to positive across the physically realized fold curve
\begin{equation}\label{eq:fold}
\begin{split}
  a = F(t) &= \frac{4t^3}{6t^2-1}, \qquad
  y = \frac{p}{6t^2-1}, \\
  b^2 &= \frac{t^4(3-2t^2)}{(6t^2-1)^2}
\end{split}
\end{equation}
for $1 < t \le \sqrt{3/2}$, where $F$ is strictly increasing and $B_F'' > 0$. Moreover,
\begin{equation}\label{eq:Ba-diff}
  B_a(t) - (1-a)^2 = \frac{(t-1)^2}{p}\bigl[(t+1)^2 - a(3t+2)\bigr].
\end{equation}
Because the limit $t\downarrow 1$ with $B_a(1) = (1-a)^2$ is excluded ($\ell>0$), while the regular extreme ring at $t=T$ satisfies $a+b = (T^2+1)/(2T) > 1$ and $T > F^{-1}(a)$, there are exactly \emph{two} distinct balanced rings at fixed $(M,J_1,J_2)$ if and only if
\begin{equation}\label{eq:two-ring-domain}
  \frac{4}{5} < a < 1, \quad 0\le b < 1-a, \quad b^2 > B_a\bigl(F^{-1}(a)\bigr).
\end{equation}
At fixed $(a,b)$ in~\eqref{eq:two-ring-domain}, the smaller root $t < F^{-1}(a)$ is the \emph{strictly fat} ring and the larger root $t > F^{-1}(a)$ is the \emph{thin} ring, matching the branch criterion $1+10\alpha+\alpha^2-2\nu^2-(1+\alpha)\nu<0$ of~\cite[Eqs.~(74)--(75)]{FMR2011} and the fold count $b<1/5$ of~\cite[Sec.~4]{ElvangRodriguez2007}. Crucially, the strictly fat region $1 < t < \sqrt{3/2}$, $p/(6t^2-1) < y \le p^{-2}$ (reflected in signed $J_2$ across $b=0$) is connected and contains exactly one member of every distinct ring pair sharing the same charges. Along the boundary $a+b=1$ ($4/5<a<1$), an extreme MP hole competes with a single nonextreme thin ring, whereas a regular extreme ring has no competitor even when horizon topology is dropped (Technical Supplement, Sec.~1.2).

Figure~\ref{fig:fold} illustrates the two roots for a fixed pair of spins.
\begin{figure}[t]
\centering\includegraphics[width=\linewidth]{Result.pdf}
\caption{Two balanced rings at $a=0.90$, $b=0.085$. The horizontal line meets the physical charge curve on either side of the fold. The open circle is the excluded limit $t=1$. The instability theorem applies to the smaller root.}
\label{fig:fold}\end{figure}
\subsection{Stationary rigidity at fixed charges}

Exact stationary uniqueness of the balanced family does not by itself exclude a nonintegrable infinitesimal stationary perturbation at fixed charges, which could create a zero mode and arrest continuation of a negative potential direction.

\begin{lemma}[Stationary rigidity at fixed charges]\label{lem:rigidity}
Consider smooth, asymptotically flat, stationary, biaxisymmetric, circular linearized vacuum perturbations of a nondegenerate ($\kappa>0$) balanced black ring that are regular at all axis intervals, the corner, and a bifurcate horizon (allowing first variations of angular velocities and surface gravity, normalized at infinity after variation). Modulo infinitesimal diffeomorphisms, the solution space coincides with the tangent space to the three-parameter balanced ring family. At fixed $(M,J_1,J_2)$, the kernel is trivial off the fold~\eqref{eq:fold} and one-dimensional (spanned by the stationary family tangent) on the fold.
\end{lemma}

\emph{Decisive proof idea} (Technical Supplement, Sec.~2). Enlarge the linearized class to permit a constant first variation of the conical angle on the finite interior axis rod, preserving even polar expansions. The map sending a linearized solution to four numbers---the two dimensional Weyl rod-length variations and $(\delta J_1,\delta J_2)$---is injective modulo diffeomorphisms. Indeed, in the kernel of these four observables, the harmonic Weyl radius and its conjugate fix all three rod endpoints without translation singularities (verified by odd reflection across conformally straightened faces), and the Komar jumps force the axial twist variations $\delta Y_i$ to vanish on both axis chains. In the $SL(3,\mathbb{R})/SO(3)$ sigma-model representation~\cite[Supplement~IV.1--IV.2]{Wen2027}, the squared target norm $|V|^2$ of the Jacobi field is bounded up to the entire finite axis, tends to zero at infinity, and obeys $\frac{1}{2}\Delta_{\mathbb{R}^3}|V|^2 = |DV|^2 - \langle R(V,d\Phi)d\Phi,V\rangle \ge 0$ by nonpositive target curvature. Bounded subharmonicity extends across line segments, killing $V$ by the maximum principle and fixing the metric via vacuum quadratures.

Three linearly independent balanced tangents come from varying $(m,\ell,x)$ (using signed $J_2$ at $b=0$). A fourth linearly independent direction with nonzero interior cone-angle variation is supplied by differentiating the unbalanced Chen--Hong--Teo family~\cite[Eqs.~(2.14) and~(3.1)--(3.7)]{CHT2011} in the balance parameter $\lambda$ at fixed roots and scale, where $\partial_\lambda\log\kappa_E < 0$ everywhere. Proving regularity of this derivative across the stationary-limit surface---where the ergosurface denominator $\widetilde{H}=0$ of~\cite[Supplement~III.2, Eqs.~(S11)--(S14)]{Wen2027} vanishes---uses the scalar elliptic principal part of the linearized Killing-block equation across $\widetilde{H}=0$ together with irreducibility of $\widetilde{H}$ on a dense open parameter set and continuity of polynomial division to rule out poles at every balanced specialization. Thus the four-dimensional extended space has a nonzero cone functional whose kernel is precisely the three balanced tangents; imposing fixed $(M,J_1,J_2)$ reduces the kernel to~\eqref{eq:Ba}.

\subsection{Horizon trace control and negative canonical potential}

Fix a nondegenerate balanced ring with maximal bridge slice $\Sigma$ from the bifurcation surface $B$ to the asymptotic end, spatial metric $g$, lapse $N = \kappa s + O(s^3)$, and shift $\beta = -\Omega + O(s^2)$ in Gaussian distance $s$ from $B$. Decompose biaxisymmetric perturbations into even ($Q$) and odd ($P$) sectors under simultaneous time and angle reversal, following Prabhu and Wald~\cite{PrabhuWald2015}. For even data, the metric variation $h$ is block diagonal and the independent mixed momentum density $j^i_I = \sqrt{g}K^i{}_I$ obeys the exact momentum constraint $\partial_i j^i_I = 0$, with variation $k = \delta j$ of zero flux and tensor norm $|k|_m^2 = 2g_{ij}f^{IJ}k^i_I k^j_J/\det g$.

At fixed background multipliers and zero flux, the even canonical potential is the Hessian $U(Q,Q) = d^2\mathcal{F}(Q,Q)$ of
\begin{equation}\label{eq:F-potential}
  \mathcal{F} = 16\pi G_5 M - 2\kappa A_B + \int_\Sigma N(|K|^2 - R)\,dV,
\end{equation}
restricted to linearized scalar constraint $C' = \delta(|K|^2-R) = 0$, zero mean-curvature variation $\delta H_B = 0$, and $\delta A_B = 0$ (which implies $\delta M = 0$ by the first law). Applying a tangential-at-$B$ spatial York decomposition $h = q + 2ug$ with $\tr q = 0$, $D^a q_{ab} = 0$, and slip condition $q_{sA}|_B = 0$ reduces the scalar constraint to $6(-\Delta + R)u = C'[q,k]$ with $\partial_s u|_B = 0$ and $u\to 0$. We complete smooth constrained data in the lapse-weighted norm
\begin{equation}\label{eq:energy-norm}
  \|Q\|_e^2 = \int_\Sigma N\bigl(|Dq|^2 + |k|_m^2\bigr)\,dV + \int_{K_0}|q|^2\,dV,
\end{equation}
where $K_0$ is a compact core containing a collar of $B$. Integrating the transverse trace-free (TT) curvature variation in~\eqref{eq:F-potential} produces a dangerous negative boundary term at $B$:
\begin{equation}\label{eq:U-form}
\begin{split}
  U(Q,Q) &= \frac{1}{2}\int_\Sigma N|Dq|^2 + 2\int_\Sigma N|k|_m^2 \\
  &\quad - \frac{\kappa}{2}\int_B q_{ss}^2 + \mathcal{R}(Q),
\end{split}
\end{equation}
where $\mathcal{R}$ is compact in~\eqref{eq:energy-norm} (Technical Supplement, Sec.~3.2).

For an unconstrained scalar field with the linearly vanishing lapse weight $N\sim\kappa s$, the boundary trace on $B$ is \emph{not} controlled by the bulk Dirichlet integral. The decisive analytical rescue is that the TT divergence equations $q_{ss}' = -\mathrm{div}_B q_{s\cdot} + O(s)q$ and $q_{sA}' = -\mathrm{div}_B q_{A\cdot} + O(s)q$ link normal and tangential derivatives across disjoint blocks of $|Dq|^2$. Integrating $\int s(\|q_{ss}\|_{B_s}^2)''\,ds$ with a collar cutoff yields the strict horizon trace bound (Technical Supplement, Sec.~3.2, Eq.~(10)):
\begin{equation}\label{eq:trace-bound}
  \kappa\int_B q_{ss}^2 \le \left(\frac{2}{3} + \epsilon\right)\int_\Sigma N|Dq|^2 + C_\epsilon\int_{K_0}|q|^2.
\end{equation}
Because the factor $2/3$ is strictly smaller than unity, $U$ is uniformly coercive modulo compact forms (Fredholm with finite negative index) and weakly lower semicontinuous under background variations, with a strictly positive energy cost for any norm defect (Technical Supplement, Secs.~3.2--3.3).

\begin{proposition}[Negative canonical potential on every strictly fat ring]\label{prop:negative-U}
On every strictly fat balanced Pomeransky--Sen'kov black ring, the fixed-charge even canonical potential $U$ has a negative direction, finite negative index, and trivial radical.
\end{proposition}

\emph{Decisive proof idea} (Technical Supplement, Secs.~4--5). First, a single explicit negative-energy seed is constructed on the singly spinning branch just above the fold $\nu = 1/2$~\cite[Eq.~(55)]{FMR2011}, where $M\propto a^{-2/3}$ has a strict maximum and $A' = 8\pi G_5 M'/\kappa < 0$ vanishes linearly while $\kappa' < 0$. Taking the fixed-$J_1$ family tangent $V = d/d\nu$ and subtracting $A'W$, where $W$ is a smooth constrained fixed-flux trial with $\delta A[W] = 1$ (adjusted to $\delta H_B = 0$ via the invertible minimal-surface Jacobi operator $\mathcal{J} = -\Delta_B - \mathrm{Ric}_{ss}$ from~\cite[Sec.~2.1, Eqs.~(8)--(11)]{HollandsWald2012}), gives the fixed-flux Schiffrin--Wald turning-point sign~\cite[Sec.~III, Eqs.~(25)--(29)]{SchiffrinWald2013}:
\begin{equation}\label{eq:seed}
  U(V - A'W, V - A'W) = -2\kappa' A' + (A')^2\mathcal{F}''(W,W) < 0.
\end{equation}

Second, negativity is open on the connected strictly fat parameter domain by smooth transport. If negativity failed at a boundary point inside the strictly fat region, normalized negative trials approaching that point would extract---by~\eqref{eq:trace-bound} and weak lower semicontinuity---a nonzero weak null vector $Q$ pairing to zero with every constrained test. Constructing the lapse and shift multipliers $(n,b)$ from the variational equation yields finite weighted collar integrals $\int s^{-1}f_{IJ}db^I\cdot db^J\,dV < \infty$ and local $H^1$ regularity across axes. To exclude a distributional line source at the bifurcation bolt $B$, we pass to the smooth complex elliptic stationary metric $G = N^2 d\tau^2 + g_{ab}(dx^a - i\beta_0^a d\tau)(dx^b - i\beta_0^b d\tau)$ on a small filled polar disk times $B$ ($\kappa\tau \bmod 2\pi$, $\beta_0 = \beta+\Omega = O(s^2)$). Integrating all derivatives onto smooth symmetric tests eliminates the boundary variation at the bolt, placing the perturbed metric $\dot G\in L^2$ in the kernel of the linearized Einstein operator on the filled disk; local Bianchi gauge and elliptic regularity then prove smoothness up to $B$ and fix the linearized surface gravity, while stationary elliptic decay at infinity brings $Q$ under Lemma~\ref{lem:rigidity}, forcing $Q=0$.

\section{Critical Weight Obstruction and Canonical-Energy Dynamics}

\subsection{Failure of weighted constraint solves in $d=4$ spatial dimensions}

In converting the negative canonical potential of Proposition~\ref{prop:negative-U} into dynamical growth, Prabhu and Wald~\cite[Sec.~5 and Appendix~A]{PrabhuWald2015} and Hollands and Wald~\cite[Appendix~B]{HollandsWald2012} solve weighted fourth-order variational equations for the formal adjoint $L^*$ of the linearized constraint operator $L$~\cite[Eqs.~(3.6), (3.10)--(3.12)]{PrabhuWald2015} acting on rescaled lapse-shift multipliers $X = M_\rho\zeta = (\rho^2\xi, \rho\xi^a)$ with $\zeta\in W^2_\rho\oplus W^1_\rho$~\cite[Eq.~(3.3)]{PrabhuWald2015},~\cite[Eq.~(112)]{HollandsWald2012}, subject to essential boundary conditions at $B$ defining the spaces $\mathcal{X}_c$ ($Y^A|_B=0$), $\mathcal{X}_{HW}$ ($Y^A|_B=0$, $Y^s|_B=f|_B$), and $\mathcal{X}_g$ ($f|_B=Y^s|_B=0$, $D_A Y^A|_B=0$) of~\cite[Eq.~(A.9)]{PrabhuWald2015} and~\cite[Eq.~(162)]{HollandsWald2012}. In five spacetime dimensions ($d=4$ spatial dimensions), this strategy encounters a structural obstruction.

\begin{proposition}[Critical scalar weight obstruction in four spatial dimensions]\label{prop:weight-obstruction}
On any asymptotically flat five-dimensional stationary black ring with falloff $g-\delta = O_\infty(r^{-2})$ and $K = O_\infty(r^{-4})$:
\begin{enumerate}
\item \emph{Loss of coercivity.} For any nonzero smooth cutoff $\psi\in C_c^\infty(1,2)$, the purely scalar sequence $\zeta_L = (\rho^{-2}\psi(\log r / L), 0)$ satisfies all boundary conditions~\cite[Eq.~(A.9a--c)]{PrabhuWald2015}, escapes every compact set with $\|\zeta_L\|_{W^2_\rho\oplus W^1_\rho}^2 \asymp L$, and obeys
\begin{equation}\label{eq:escaping}
  \frac{\|L^* M_\rho\zeta_L\|_2}{\|\zeta_L\|_{W^2_\rho\oplus W^1_\rho}} = O(L^{-1}) \qquad (L\to\infty),
\end{equation}
disproving the lower estimate in~\cite[Eq.~(A.6)]{PrabhuWald2015} and~\cite[Appendix~B, Eqs.~(163) and~(168)--(169)]{HollandsWald2012} for $d=4$, even modulo any compact remainder or finite-dimensional subspace.
\item \emph{Nonexistence on smooth compact sources.} On a rotating nondegenerate ring there exist smooth compactly supported sources in the open slice---chosen in the image under $L$ of smooth compact data for $\mathcal{X}_c$ and $\mathcal{X}_{HW}$ (obstructing~\cite[Eqs.~(A.10), (A.15)--(A.16)]{PrabhuWald2015} and~\cite[Eqs.~(160)--(164)]{HollandsWald2012}), and as positive-weight smooth sources for $\mathcal{X}_g$---for which the variational problem $\langle L^*X, L^*V\rangle = \langle Y, V\rangle$ admits no multiplier $X$ with $M_\rho^{-1}X\in W^2_\rho\oplus W^1_\rho$. The same obstruction applies to the literal boundary expression~\cite[Eq.~(116)]{HollandsWald2012} on a $U(2)$-symmetric subextreme equal-spin MP black hole.
\end{enumerate}
\end{proposition}

\emph{Decisive proof idea} (Technical Supplement, Appendix~A). The scalar multiplier $f = \rho^2\xi$ carries the Chru\'sciel--Delay weight parameter $\sigma = 2 - d/2 = 0$, precisely an excluded critical value in the iterated scalar estimate~\cite[Eqs.~(7.2) and~(7.10), Theorem~7.4]{ChruscielDelay2003} (whose vector analogue~\cite[Proposition~7.2]{ChruscielDelay2003} succeeds only after eliminating constant spherical harmonics). For $f_L = \psi(\log r / L)$, exact integration of the flat principal part yields $\|\delta\Delta f_L - \partial^2 f_L\|_2^2 = |S^3|(12L^{-1}\int|\psi'|^2 + 3L^{-3}\int|\psi''|^2)$, while metric and $K$ errors decay exponentially in $L$, proving~\eqref{eq:escaping}.

For nonexistence in $\mathcal{X}_c$ and $\mathcal{X}_{HW}$, let $\mathcal{T}$ be the Killing initial data of the normalized stationary field $T$ ($L^*\mathcal{T}=0$, lapse $1+O_\infty(r^{-2})$, nonzero tangential shift $-\Omega^I\phi_I$ at $B$), let $\eta$ vanish near $B$ and equal $1$ near infinity, and take the smooth compact source $Y_0 = LP$ with $P = L^*(\eta\mathcal{T})$. Cutting $\eta\mathcal{T}$ off logarithmically places $P$ in the $L^2$-closure of images of admissible compact tests, while dyadic cutoffs place $L^*X$ in the same closure for any putative solution $X$. Thus $L^*(X - \eta\mathcal{T}) = 0$, making $Q = X - \eta\mathcal{T} + \mathcal{T}$ Killing initial data agreeing with $X$ on the end. Elliptic scaling and radial Killing transport from infinity force $Q \equiv 0$, so $X = \eta\mathcal{T} - \mathcal{T}$, whose tangential shift $+\Omega^I\phi_I$ at $B$ violates $Y^A|_B = 0$. In $\mathcal{X}_g$, $\mathcal{T}$ itself obeys the trace conditions, so testing $Y_1 = \zeta\mathcal{T}$ against logarithmic cutoffs of $\mathcal{T}$ produces a contradiction directly.

\subsection{Bypassing weighted solves: canonical-energy wave completion and exponential growth}

Instead of projecting constrained data via weighted multiplier equations, we build the dynamics directly on smooth torus-invariant linearized vacuum solutions and complete in a norm determined by the canonical energy.

Fix a strictly fat ring with horizon generator $\chi = T + \Omega^I\phi_I$. Consider the space $\mathcal{S}$ of real, smooth, torus-invariant solutions of the linearized vacuum equations in background linear wave gauge with regular Cauchy jets up to $B$, stationary asymptotically Cartesian falloff $O_\infty(r^{-3})$ for the metric variation and $O_\infty(r^{-4})$ for its first time derivative, linearized constraints, and boundary conditions
\begin{equation}\label{eq:cut-conds}
  \delta M = \delta J_I = 0, \quad \delta dA_B = 0, \quad \delta\theta_+ = \delta\theta_- = 0.
\end{equation}
Using rescaled annular wave estimates at infinity and local boost regularity at $B$, finite Killing translations $S(t)$ preserve $\mathcal{S}$ as a group before any quotient, with simultaneous time-angle reversal $I$ obeying $IS(t)I = S(-t)$ (Technical Supplement, Sec.~6.1). Writing $W(X,Z) = \int_\Sigma(p_X^{ab}h_{Z,ab} - h_{X,ab}p_Z^{ab})$ and $E(X,Z) = W(X,\dot Z)$ for ADM data $X=(h_X,p_X)$, direct variation of the integrated stationary ADM Hamiltonian $\mathcal{H}$ with fixed $(N, \beta+\Omega^I\phi_I)$ shows that all boundary and corner terms at $B$ and infinity cancel under~\eqref{eq:cut-conds}, establishing conservation of $W$ and $E$ and the even/odd orthogonal splitting $E = U \oplus K_o$ without evolving in York gauge.

\begin{proposition}[Canonical-energy completion, odd-block range, and exponential growth]\label{prop:growth}
On every strictly fat balanced ring:
\begin{enumerate}
\item The odd canonical energy $K_o$ is nonnegative on $\mathcal{S}$, and liftable smooth even data in $\mathcal{S}$ are dense in the completion $\mathcal{Q}$ of~\eqref{eq:energy-norm}.
\item Quotienting $\mathcal{S}$ by the radical of $E$ and completing in the equivalent norm $\|X\|_*^2 = E(X,X) + 2\sum_{i=1}^m |E(X,e_i)|^2$ (for an $E$-orthonormal smooth basis $e_1,\dots,e_m$ of a maximal negative subspace of $U$) yields a strongly continuous group $S(t)$ on $\mathcal{Q}\oplus\mathcal{P}$ whose closed generator $A(Q,P) = (CP, DQ)$ satisfies $D = -C^*J$ with $J = 1 - 2\Pi_-$.
\item There exists a smooth liftable even datum $Y\in\mathcal{S}$ with $U(Y,Y) < 0$ lying in the range of the closed odd evolution block $C$. Consequently, the self-adjoint finite-rank shifted spectral operator (unrelated to the constraint operator of Proposition~\ref{prop:weight-obstruction})
\begin{equation}\label{eq:L-op}
  L = C^*JC = C^*C - 2\sum_{i=1}^m (C^*e_i)\langle C^*e_i,\cdot\rangle_o
\end{equation}
has a negative minimum eigenvalue $-\sigma^2 < 0$, and there exists a smooth odd initial datum $P_0\in\mathcal{S}$ whose even component evolves as
\begin{equation}\label{eq:growth-formula}
  Q(t) = C\frac{\sin(t\sqrt{L})}{\sqrt{L}}P_0,
\end{equation}
growing as $e^{\sigma t} CP_*/(2\sigma)$ with $CP_*\ne 0$.
\end{enumerate}
\end{proposition}

\emph{Decisive proof idea} (Technical Supplement, Secs.~6.2--6.6). Three technical steps make Proposition~\ref{prop:growth} completely independent of the failed $d=4$ scalar constraint estimate:
\begin{itemize}
\item \emph{Nonnegativity of $K_o$.} Expressing $K_o(P,P)$ in the horizontal-vertical connection coframe $(dx^i, d\phi^I+\alpha_i^I dx^i)$ yields the explicit positive-plus-trace form
\begin{equation}\label{eq:Ko}
  K_o(P,P) = 2\int_\Sigma N\left(|Z_P|^2 - \frac{1}{3}(\tr Z_P)^2 + \frac{1}{4}|d\alpha|_f^2\right)dV.
\end{equation}
Removing $\tr Z_P$ by compactly cut-off normal slice deformations solving $(\Delta - |K|^2)\xi = (\tr Z_P)/3$, $\xi|_B = 0$---following~\cite[Eqs.~(4.20)--(4.28)]{PrabhuWald2015} with the sign correction of~\cite[footnotes~12--13]{PSW2016}---leaves $E$ and $W$ invariant and eliminates the trace term in the limit, establishing $K_o \ge 0$.
\item \emph{Density of liftable data via the vector York estimate.} Cutting off the stream potentials $w_I$ (where $k^i_I = \varepsilon^{ij}\partial_j w_I$) and $q$ on $R_0 < r < 2R_0$ creates an $L^2$ divergence error $F$ removed by the annular slip York estimate $\|DL_g X\|_2 + \|L_g X\|_{L^2(\mathrm{core})} \le C\|F\|_2$. Crucially, this \emph{vector} estimate avoids the scalar obstruction of Proposition~\ref{prop:weight-obstruction}: torus invariance forces every Cartesian component of the flat vector solution $X_0$ to have zero spherical mean, so spherical Poincar\'e plus Hardy yields $\|r^{-2}X_0\|_2 + \|r^{-1}\partial X_0\|_2 \le C\|\partial^2 X_0\|_2$. Restoring the scalar constraint and zero area removes the $O(r^{-2})$ monopole via the smooth first law, giving $O_\infty(r^{-3})$ metric decay and exact pointwise $\delta dA_B = 0$ via a compact tangential diffeomorphism.
\item \emph{Membership in $\mathrm{Ran}\,C$ via a horizon-cutoff negative trial.} Starting from a smooth negative trial with compactly supported $k$, we transform to spatial Gaussian gauge near $B$ ($h_{sa}=0$, $\tr_{B_s}h = O(s^2)$) and multiply both $h$ and $w$ by a logarithmic horizon cutoff $\chi_\epsilon$ supported on $s\ge \epsilon^2$ (equal to $1$ for $s\ge\epsilon$). Because the normal-derivative terms in the energy variation contract against zero normal slots, the $O(|\log\epsilon|^{-1})$ scalar residual can be repaired by a zero-Dirichlet conformal shift plus a small compact normal displacement from $\mathcal{J}^{-1}$ without introducing metric or normal-flux traces at $B$. The resulting liftable trial $Y$ satisfies $h_Y|_B = 0$, $k_{Y,I}^s|_B = 0$, and $U(Y,Y)<0$. Integrating the curl in $W(P,Y)$ onto the connection then produces no boundary term at $B$ and yields $|W(P,Y)| \le C_Y K_o(P,P)^{1/2}$. By duality on the generator core, $v\in\mathrm{Dom}\,D^* = \mathrm{Dom}\,C$ representing $W(Y,\cdot)$ satisfies $Cv = -Y$, giving a negative value of the quadratic form of~\eqref{eq:L-op} on $\mathrm{Dom}\,C$ and hence~\eqref{eq:growth-formula}.
\end{itemize}

\section{Physical Mode Selection and Nonlinear Separation}\label{sec:mode-nonlinear}

Energy growth in the completion~\eqref{eq:growth-formula} does not specify asymptotic radial boundary conditions on a separated mode, nor does it directly control nonlinear vacuum evolutions under arbitrary changes of coordinates and slicing. We now extract an actual physical vacuum mode and promote it to nonlinear Lyapunov departure.

\subsection{Local geometric Cauchy-data topology and main dynamical statement}

Introduce a stationary future-crossing time $\tau$ that is regular across the future event horizon, coincides with Killing time $t$ on a neighborhood of a compact exterior observation region and near spatial infinity, and has spacelike slices ending at a strictly spacelike outflow cut $x = -d < 0$ inside the background horizon (no boundary condition is imposed at outflow). Let $X_0$ be this initial slice. For a fixed integer $k \ge 6$ and any fixed polynomial weight $\langle r\rangle^b$ ($b \ge 0$), measure initial Cauchy-data perturbations $(\gamma-\gamma_0, K-K_0)$ in the weighted Sobolev norm
\begin{equation}\label{eq:initial-norm}
\begin{split}
  &\|\langle r\rangle^b(\gamma-\gamma_0)\|_{H^k(X_0)} \\
  &\quad + \|\langle r\rangle^b(K-K_0)\|_{H^{k-1}(X_0)}.
\end{split}
\end{equation}

Let $U$ be a compact smooth connected invariant subdomain of the open exterior lying in the region where the crossing and Killing slices coincide and containing a compact observation annulus, and set $\mathcal{B}_k = H^k(U)\oplus H^{k-1}(U)$. On a slightly enlarged compact spacetime slab centered at time zero, let $g_\tau$ denote the evolving metric translated from center time $\tau$, let $F_0$ be the central embedding of $U$, and let $\mathcal{I}_{g'}(E) = (E^*g', K_{g'}(E))$ be the induced metric and future-normal second fundamental form of an embedding $E$. Writing $\mathcal{E}_\delta$ for the radius-$\delta$ ball in $H^{k+1}$ of spacelike embeddings around $F_0$ in a fixed smooth exponential chart, define the local two-surface geometric separation
\begin{equation}\label{eq:two-surface-dist}
  d_U(g_\tau, g_0) = \inf_{E,F\in\mathcal{E}_\delta}
  \bigl\|\mathcal{I}_{g_\tau}(E) - \mathcal{I}_{g_0}(F)\bigr\|_{\mathcal{B}_k}.
\end{equation}
Crucially, $E$ and $F$ vary \emph{independently} with no symmetry restriction, permitting independent spatial diffeomorphisms and local reslicings of both the perturbed and reference surfaces at all times. Keeping the perturbed slice fixed ($E = F_0$) can only increase $d_U$.

\begin{proposition}[Physical outgoing mode and nonlinear local geometric separation]\label{prop:mode-nonlinear}
On every strictly fat balanced Pomeransky--Sen'kov black ring with leading growth rate $\sigma>0$ from Proposition~\ref{prop:growth}:
\begin{enumerate}
\item There exists a compact exterior linear functional $\mathfrak{l}$ annihilating all infinitesimal diffeomorphisms on even data, and a real, biaxisymmetric, non-gauge linearized vacuum mode $H_{\mathrm{phys}} = e^{\sigma\tau}h$, smooth on the axes and up to the future event horizon, exponentially decaying (outgoing) at spatial infinity with vanishing ADM charge variations, and satisfying $\mathfrak{l}(\delta d[H_{\mathrm{phys}}]|_{\tau=0}) \ne 0$.
\item There exist a fixed subdomain $U$, embedding radius $\delta>0$, positive constant $c_*$, and an exact smooth vacuum spacetime $g$ on the exterior and interior outflow collar having the exact same ADM charges $(M,J_1,J_2)$ as $g_0$ such that the backward-translated initial slices at $-T$ converge to $(\gamma_0,K_0)$ in~\eqref{eq:initial-norm} for every fixed $(k,b)$ as $T\to\infty$, while at a fixed future-shifted time $\tau_*$ (elapsed time $T+\tau_*$) the induced exterior data obey $d_U(g_{\tau_*}, g_0) \ge c_* e^{\sigma\tau_*} > 0$.
\end{enumerate}
\end{proposition}

\subsection{Decisive proof ideas}

\emph{Compact exterior functional and fixed-frequency Fredholm inverse} (Technical Supplement, Secs.~7.1--7.3). On exhausting compact annuli in the open slice, the horizontal spatial gauge image is closed modulo finite-dimensional Killing fields. If an even class in $\mathcal{Q}$ were pure gauge on every compact annulus, it would be globally pure gauge with vanishing normal trace at $B$ (by testing the twice-integrated scalar constraint against $\mathcal{J}^{-1}$) and rapid end decay, forcing the class to vanish. Hence some bounded linear functional $\mathfrak{l}$ on a compact exterior annulus separates the leading growth coefficient $CP_*/(2\sigma)$ in~\eqref{eq:growth-formula} from all infinitesimal gauge variations. By~\eqref{eq:growth-formula}, the Laplace transform of the observed signal for the smooth wave solution with odd input $P_0$ has a \emph{simple} pole at $z = \sigma > 0$, while every such compact even observation sees at most a simple pole at $\sigma$.

To establish meromorphicity and boundary regularity of the transformed wave solution itself, we invert the fixed-frequency reduced metric and one-form wave operators $P(z)$ ($\partial_\tau = z$, $\RePart z > 0$) on invariant sections from $\mathcal{X}^l = \{u\in H^{l+1}: P(0)u\in H^l\}$ to $H^l$ with extendible spaces at outflow. Away from the horizon the spatial symbol is elliptic at zero angular momentum (adding minus the squared axial Lie derivatives locally handles the axes without coordinate singularities); at the horizon, the Gaussian null principal symbol $(2\kappa x + O(x^2))\xi^2 + O(x)\xi\eta + \gamma^{AB}\eta_A\eta_B$ has radial conormals at $x=0$ with rays exiting to the spacelike outflow cut, and Vasy's above-threshold radial estimate~\cite[Secs.~2.2--2.5, Proposition~2.2, and Remarks~2.1,~2.5]{Vasy2010} yields high-order Sobolev regularity across $x=0$; at infinity the limiting symbol $|\xi|^2 + z^2$ gives elliptic invertibility. Analytic Fredholm continuation from large real $z$ (where the inverse is the Laplace integral of the forward wave propagator) proves meromorphicity with smooth finite-rank principal parts. Conjugating the exterior estimate by a truncated exponential weight $e^{\gamma r}$ ($0 < \gamma < z$) proves exponential decay of homogeneous coefficients at real $z > 0$, selecting the \emph{outgoing} branch (whereas the incoming branch grows exponentially at spatial infinity).

\emph{Removing polynomial gauge chains} (Technical Supplement, Sec.~7.4). Taking the residue of $e^{z\tau}$ times the transformed metric at $z = \sigma$ produces a real wave-gauge linearized vacuum polynomial $H_1 = e^{\sigma\tau}\sum_{j=1}^m \tau^{j-1}H_{-j}/(j-1)!$ whose induced data have nonzero $\mathfrak{l}$-observation. If $H_1$ has degree $q > 0$, its highest term $H = e^{\sigma t}h_q$ is invisible to every compact exterior even observation because~\eqref{eq:growth-formula} permits at most a simple pole at $\sigma$. Thus $H + I^*H$ has pure-gauge initial data and is pure gauge on the open DOC. Since $I_*T = -T$, applying $\mathcal{L}_T + \sigma$ gives $2\sigma H = (\mathcal{L}_T+\sigma)(H+I^*H) = \mathcal{L}_Z g_0$. Averaging over $U(1)^2$ and inverting $\mathcal{L}_T - \sigma$ on Killing fields fixes an invariant frequency-$\sigma$ vector $Z$ whose spatial decay and horizon smoothness follow from Killing transport. Subtracting $\mathcal{L}_{\tau^q Z}g_0$ lowers the polynomial degree without altering any compact even observation; iterating to degree zero leaves
\begin{equation}\label{eq:H-decomp}
  H_1 = H_{\mathrm{phys}} + \mathcal{L}_{Z_1}g_0, \qquad
  H_{\mathrm{phys}} = e^{\sigma\tau}h,
\end{equation}
establishing part~1 of Proposition~\ref{prop:mode-nonlinear} and parts~1--2 of Theorem~\ref{thm:main}.

\emph{Past-asymptotic nonlinear construction at all resonances} (Technical Supplement, Secs.~8.1--8.2). The harmonic residue $H_1$ solves the full linearized vacuum equations also on the interior outflow collar (by an energy Gronwall bound in $u = -x > 0$ from vanishing of the gauge one-form to all orders at the horizon). Adapting D'Ambrosio's past-asymptotic framework~\cite[Secs.~5--7 and~9]{DAmbrosio2026} to a curved ring without a flat product momentum, we build a formal vacuum expansion $g_0 + \sum_{j\ge 1} H_j$ with $H_j = e^{j\sigma\tau}\times\text{poly}(\tau)$. At each order $j$, the Bianchi identity makes the transformed divergence $B(z)F(z)$ of the Laurent source $F(z)$ holomorphic at $z_0 = j\sigma > 0$, but passing through a coincident gauge or metric resonance requires $B(z)F(z)$ to vanish \emph{as a germ}. Using contravariant densities, $B(z_0)^*$ is equivalent to the frequency-$(-z_0)$ Killing operator; with Dirichlet data at outflow, the nonzero frequency $z_0 > 0$ and the absence of real-frequency Killing fields yield $\|V\|_{H^1}\le C\|B(z_0)^*V\|_2$, making $B(z)B(z_0)^*$ strongly elliptic and invertible near $z_0$ even across the horizon. Subtracting $R(z)B(z)F(z)$ with the holomorphic right inverse $R(z) = B(z_0)^*[B(z)B(z_0)^*]^{-1}$ modifies $F$ only holomorphically while enforcing exact germ conservation. Inverting the reduced Einstein operator via the Fredholm resolvent and taking the residue absorbs all resonances into polynomial powers of $\tau$.

Borel-summing the formal series with past cutoffs produces a smooth approximate metric $g_a$ whose Ricci error is $O(e^{L\tau})$ for every $L>0$ in every fixed weighted Sobolev norm. Solving the nonlinear Einstein equations in generalized wave gauge with reference connection $g_a$ from initial time $-T$ yields commuted energy bounds $E_l(t) \le C_l\int_{-T}^t e^{C_l(t-s)}\|\langle r\rangle^b\mathrm{Ric}(g_a)(s)\|_{H^l}\,ds$ (with good sign at the spacelike outflow boundary). Choosing $L > C_l$ closes the smallness bootstrap uniformly in $T$ up to a fixed negative time, and passing to $T\to\infty$ yields an exact smooth vacuum metric $g$ differing from $g_a$ by a term flat to every exponential order as $\tau\to-\infty$. Rapid spatial decay on every slice preserves $(M,J_1,J_2)$ identically.

\emph{Separation under independent reslicings of both surfaces} (Technical Supplement, Sec.~8.3). Extend $\mathfrak{l}$ algebraically to a bounded linear functional $\ell$ on $\mathcal{B}_k$ annihilating the full infinitesimal embedding orbit of $\mathcal{I} = \mathcal{I}_{g_0}$. On the centered slab at $\tau\to-\infty$, equation~\eqref{eq:H-decomp} gives $g_\tau = \Phi_\tau^*g_0 + a_\tau H_{\mathrm{phys}} + o(a_\tau)$, where $a_\tau = e^{\sigma\tau}$ and $\Phi_\tau$ is the time-one flow of the translated $Z_1$. In Gaussian normal coordinates about $F_0$, the derivative $\mathcal{D}$ of $\mathcal{I}$ on a tangent deformation $V = Y + fn$ is
\begin{equation}\label{eq:D-emb}
\begin{split}
  \mathcal{D}(Y,f) = \bigl(&\mathcal{L}_Y\gamma_0 + 2fK_0,\\
  &\mathcal{L}_Y K_0 + D^2 f + f\,\partial_n K_0\bigr).
\end{split}
\end{equation}
Differentiated spatial Korn and Hessian estimates (requiring no boundary conditions on $U$) show that $\mathcal{D}$ has finite-dimensional kernel $\mathcal{Z}$ and satisfies $\|V\|_{H^{k+1}} \le C\|\mathcal{D}V\|_{\mathcal{B}_k}$ for $V\perp_{L^2}\mathcal{Z}$. Every element of $\mathcal{Z}$ obeys the vacuum Killing-initial-data equations~\cite[Sec.~2]{BeigChrusciel1996} and integrates to a local Killing vector on the interior of $U$; because the explicit balanced ring exterior is real-analytic, radial Killing transport and analytic continuation extend a basis of $\mathcal{Z}$ to local background isometries on a common neighborhood of $\overline{U}$.

For arbitrary $E,F\in\mathcal{E}_\delta$, put $E' = \Phi_\tau\circ E$. Postcomposing $F$ with the local Killing flows leaves $\mathcal{I}(F)$ unchanged and---by the implicit function theorem---normalizes the chart difference $V = F - E'$ orthogonal to $\mathcal{Z}$. Because $\ell\mathcal{D} = 0$ while $|\ell(\partial_g\mathcal{I}_{g_0}(E)[H_{\mathrm{phys}}])| \ge c_0 > 0$ uniformly on $\mathcal{E}_\delta$, Taylor expansion of $\mathcal{I}(F) - \mathcal{I}(E')$ gives $\|V\|_{H^{k+1}} \le C(a_\tau + \delta\|V\|_{H^{k+1}})$ and $|\ell(\mathcal{I}(F)-\mathcal{I}(E'))| \le C\delta\|V\|_{H^{k+1}}$ whenever the distance is $O(a_\tau)$. Choosing $\delta$ small enough to absorb both $\delta$-terms and then $\tau = \tau_*$ sufficiently negative yields the uniform bound
\begin{equation}\label{eq:sep-bound}
  d_U(g_{\tau_*}, g_0) \ge \min\bigl\{C_0,\, c_0/(4\|\ell\|)\bigr\}\,e^{\sigma\tau_*}.
\end{equation}
Translating the past slices of $g$ at $-T$ to initial time zero proves part~2 of Proposition~\ref{prop:mode-nonlinear} and completes the proof of Theorem~\ref{thm:main}.

\section{Topology-Free Comparison: Remaining Strip and Synchronization Exception}\label{sec:topology-free}

Dropping the fixed-topology condition in Kol's question~\cite{Kol2002} leaves only comparisons between a balanced thin black ring (including the fold) and a spherical MP black hole, since Theorem~\ref{thm:main} eliminates every strictly fat ring and regular extreme rings have no competitors.

\begin{proposition}[Topology-free coexistence strip and radiative flux balance]\label{prop:topology-free}
Let $\varphi = (1+\sqrt{5})/2$ and let $(t,x)$ be the ring parameters of Sec.~\ref{sec:charge-potential}.
\begin{enumerate}
\item \emph{Exact remaining comparison set.} Every remaining pair of distinct stationary exteriors with equal $(M,J_1,J_2)$ in the classification class consists of one spherical MP exterior (subextreme or extreme) and one nonextreme ring on the thin side (including the fold) parametrized precisely by
\begin{equation}\label{eq:remaining-strip}
\begin{split}
  &1 < t < \varphi, \\
  &\frac{2-t}{3t+2} \le x^2 \le
  \min\!\left(\frac{2t^2-1}{6t^2-1},\, \frac{1}{(2t^2-1)^2}\right),
\end{split}
\end{equation}
equivalently $\sqrt{5}-2 < x \le 1/2$ and
\begin{equation}\label{eq:remaining-t}
\begin{split}
  &\max\!\left(\frac{2(1-x^2)}{1+3x^2},\, \sqrt{\frac{1-x^2}{2-6x^2}}\right)
  \le t \le \sqrt{\frac{1+1/x}{2}}, \\
  &t > 1.
\end{split}
\end{equation}
Along $x^2 = 1/5$ as $t\downarrow 1$ (excluded endpoint), $1-a-b \sim (t-1)^3$ while the superradiant frequency ratio diverges as $2\Omega_1/\kappa \sim (1+1/\sqrt{5})/[2(t-1)]$.
\item \emph{Nonsynchronized radiative flux balance and synchronization exception.} For a real vacuum harmonic perturbation with dependence $e^{-i\omega t + im_I\phi^I}$, nonzero real frequency $\omega\ne 0$, and \emph{nonsynchronized} horizon frequency $\omega - m_1\Omega_1 - m_2\Omega_2 \ne 0$, integrating the vacuum symplectic current~\cite[Eqs.~(20)--(23) and~(99)--(104)]{HollandsWald2012} over one period yields
\begin{equation}\label{eq:flux-balance}
  0 = \omega^2\mathcal{P}_\infty + \omega(\omega - m_1\Omega_1 - m_2\Omega_2)\mathcal{P}_H,
\end{equation}
with positive radiative amplitude functionals $\mathcal{P}_\infty, \mathcal{P}_H$. At \emph{synchronization} ($\omega = m_1\Omega_1 + m_2\Omega_2$), the generator frequency vanishes and the division $\mathcal{L}_T h = \omega\mathcal{L}_\chi h/(\omega - m_I\Omega_I)$ used to derive~\eqref{eq:flux-balance} is unavailable.
\end{enumerate}
\end{proposition}

\emph{Physical implications and open status} (Technical Supplement, Sec.~9). From~\cite[Eqs.~(3.6)--(3.8), (4.6), and~(4.8)]{CHT2011}, the ring area, primary angular velocity, and surface gravity on~\eqref{eq:remaining-strip} are $A/(2\pi^2 m^{3/2}) = \sqrt{1-x^2}(1+px)/(4t)$, $\Omega_1\sqrt{m} = 1/t$, and $\kappa\sqrt{m} = 4t(t^2-1)x/[\sqrt{1-x^2}(1+px)]$. Decreasing $t$ at fixed $x$ from the singly spinning upper edge $t = \sqrt{(1+1/x)/2}$ ($\nu = x$) adds transverse spin monotonically ($\partial_t b^2|_x < 0$). Because $2\Omega_1/\kappa$ diverges near $x^2 = 1/5$, $t\downarrow 1$, a fixed numerical search box in the normalized frequency $\omega/\kappa$ can lose a physical mode of finite frequency $\omega\sqrt{m}$.

Unlike axisymmetric perturbations---where $\omega\ne 0$ makes both terms of~\eqref{eq:flux-balance} positive for radiating waves---a nonaxisymmetric $(m_1,m_2) = (2,0)$ harmonic at $\omega = \Omega_1$ has $\omega - m_I\Omega_I = -\Omega_1 \ne 0$, allowing equal nonzero radiative norms to satisfy~\eqref{eq:flux-balance} everywhere in~\eqref{eq:remaining-strip}. Thus a nonaxisymmetric instability can cross zero growth at a real radiating frequency without passing through any stationary zero mode, so the stationary rigidity mechanism of Sec.~\ref{sec:charge-potential} does not control it. Along the singly spinning edge, Santos and Way~\cite[Figs.~1--2]{SantosWay2015} find growing $m_1=2, m_2=0$ modes over their retained range $\nu \in [0.144, 0.52]$, and Figueras, Kunesch, and Tunyasuvunakool~\cite[Figs.~1--2 and supplemental Table~I]{FKT2016} separate elastic and thickness growth rates in nonlinear evolutions (the elastic mode being the relevant competitor inside~\eqref{eq:remaining-strip}, where the rod ratio stays bounded away from the boosted-string limit). When signed transverse spin $b$ is turned on, transverse reflection ceases to be a symmetry, coupling the even and odd transverse parity blocks $P_\pm$; for an isolated simple pole, the leading shift is quadratic with Schur form $b^2(\frac{1}{2}P_{++}'' - P_{+-}'P_{--}^{-1}P_{-+}')$, whose sign is unconstrained because outgoing/ingoing boundary conditions render the operator non-self-adjoint.

On the spherical MP side, the separated singly spinning perturbation study of Santos~\cite[Fig.~1 and supplemental Table~S2]{Santos2026} tracks a damped branch only up to $a_{\mathrm{MP}}/r_+ = 2$, corresponding to $a \le 2/\sqrt{5} < \sqrt{27/32}$, strictly below the single-spin ring coexistence threshold. On the extreme-MP boundary $a+b=1$, Murata's conserved horizon charge $I_2$~\cite[Secs.~6--7]{Murata2012} yields a conditional polynomial growth obstruction for transverse derivatives (requiring $I_2\ne 0$ and lower-order horizon decay), distinct from an exponential mode. Consequently, when horizon topology is not fixed, Kol's stable uniqueness question remains open across the exact strip~\eqref{eq:remaining-strip} for mode stability, bounded general linear evolution, and nonlinear local geometric stability alike: settling it requires either proving instability of at least one member of every pair in~\eqref{eq:remaining-strip} or establishing stability of both members across all angular sectors and high frequencies.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25897977/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25897977}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}


\begin{thebibliography}{99}
\bibitem{DAmbrosio2026} I. D'Ambrosio, Nonlinear instability of rotating subextremal Kerr with massive scalar or Proca fields and of its vacuum torus products, Hexagon 2612.10299v1.
\end{thebibliography}
\end{document}